\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Boolean Algebras, Boolean Rings, Ultrafilters, and the Finite Stone Representation Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{BooleanAlgebras.lean}, namespace \texttt{BooleanAlgebras}) of classical finite Boolean algebra theory, uniting lattice-theoretic axioms, ring-theoretic duality, filter and ultrafilter characterizations, atomic decomposition, and the finite Stone representation theorem. Starting from a distributive complemented lattice axiomatization (\texttt{BoolAlg}), we machine-check: (i)~idempotence, absorption, uniqueness of complements, involution, De Morgan's laws, and the derived partial order with order-reversing complementation; (ii)~the Stone equivalence between Boolean algebras and Boolean rings (\texttt{BoolRing}) via symmetric difference $a \triangle b = (a \sqcap b^c) \sqcup (a^c \sqcap b)$, including the exact round-trip bijection (\texttt{boolAlg\_of\_\allowbreak boolRing\_of\_boolAlg} and \texttt{boolRing\_of\_\allowbreak boolAlg\_of\_boolRing}) alongside a standalone proof that every idempotent associative ring has characteristic~$2$ and is commutative; (iii)~filters, proper filters, prime filters, maximal proper filters, the ultrafilter equivalence theorem (\texttt{ultrafilter\_tfae}), and the characterization of principal ultrafilters as atoms (\texttt{principalFilter\_\allowbreak isUltra\_iff\_isAtom}); and (iv)~for any finite Boolean algebra on $\mathrm{Fin}\,n$, the existence of atoms below every nonzero element (\texttt{exists\_atom\_le}), atomic join decomposition (\texttt{eq\_sup\_atoms\_below}), principality of all finite ultrafilters (\texttt{finite\_\allowbreak ultrafilter\_principal}), the finite Stone representation isomorphism onto the power-set algebra on its atoms (\texttt{finite\_stone\_\allowbreak representation}), and the exact cardinality theorem $n = 2^{|\mathrm{Atoms}(B)|}$ (\texttt{finite\_boolAlg\_\allowbreak card\_pow\_two}). All 26 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with 13 audited declarations using fewer or none).
\end{abstract}


\section{Introduction}
Boolean algebras stand at the foundation of mathematical logic, order theory, and digital circuit theory \cite{boole1854,huntington1904,halmos1963,koppelberg1989}. In his landmark 1936 memoir, Marshall~H.~Stone established two deep structural equivalences \cite{stone1936}: first, every Boolean algebra is canonically equivalent to a Boolean ring (a unital ring in which every element is idempotent); second, every Boolean algebra embeds into a field of sets, and in the finite case every Boolean algebra is isomorphic to the full power-set algebra of its set of atoms.

This manuscript accompanies a single-file Lean~4.37.1 formalization (\texttt{BooleanAlgebras.lean}, namespace \texttt{BooleanAlgebras}) built with zero Mathlib or external package dependencies. Every theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021}; the verbatim verification log and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Boolean Algebras and Derived Order Laws}

\begin{definition}[Boolean Algebra]
A \emph{Boolean algebra} on a carrier type $B$ (\texttt{BoolAlg B}) consists of constants $\bot, \top : B$, binary operations $\sqcup, \sqcap : B \to B \to B$, and unary complementation $(-)^c : B \to B$ satisfying commutativity and associativity of $\sqcup$ and $\sqcap$, identity laws $a \sqcup \bot = a$ and $a \sqcap \top = a$, mutual distributivity
\[
a \sqcup (b \sqcap c) = (a \sqcup b) \sqcap (a \sqcup c), \qquad
a \sqcap (b \sqcup c) = (a \sqcap b) \sqcup (a \sqcap c),
\]
and complementation laws $a \sqcup a^c = \top$ and $a \sqcap a^c = \bot$.
\end{definition}

From these ten axioms alone---with no axioms from classical logic---the formalization derives the full equational calculus of Boolean lattices.

\begin{theorem}[Lattice, Complementation, and De Morgan Laws]
In every Boolean algebra $B$, for all $a, b \in B$:
\begin{enumerate}
\item \textbf{Idempotence and bounds:} $a \sqcup a = a$ (\texttt{sup\_idem}), $a \sqcap a = a$ (\texttt{inf\_idem}), $a \sqcup \top = \top$ (\texttt{sup\_top}), and $a \sqcap \bot = \bot$ (\texttt{inf\_bot}).
\item \textbf{Absorption:} $a \sqcup (a \sqcap b) = a$ (\texttt{sup\_inf\_self}) and $a \sqcap (a \sqcup b) = a$ (\texttt{inf\_sup\_self}).
\item \textbf{Uniqueness of complements and involution:} if $a \sqcup b = \top$ and $a \sqcap b = \bot$, then $b = a^c$ (\texttt{compl\_unique}); consequently $(a^c)^c = a$ (\texttt{compl\_compl}), $\bot^c = \top$ (\texttt{compl\_bot}), and $\top^c = \bot$ (\texttt{compl\_top}).
\item \textbf{De Morgan's laws:} $(a \sqcup b)^c = a^c \sqcap b^c$ (\texttt{compl\_sup}) and $(a \sqcap b)^c = a^c \sqcup b^c$ (\texttt{compl\_inf}).
\end{enumerate}
\end{theorem}
\begin{proof}
Idempotence of join follows from $a \sqcup a = (a \sqcup a) \sqcap (a \sqcup a^c) = a \sqcup (a \sqcap a^c) = a$, and dually for meet. Bounds follow from $a \sqcup \top = a \sqcup (a \sqcup a^c) = (a \sqcup a) \sqcup a^c = \top$, and absorption from $a \sqcup (a \sqcap b) = a \sqcap (\top \sqcup b) = a$. For complement uniqueness,
\[
b = b \sqcap (a \sqcup a^c) = (a \sqcap b) \sqcup (b \sqcap a^c) = (a \sqcap a^c) \sqcup (b \sqcap a^c) = (a \sqcup b) \sqcap a^c = a^c.
\]
Involution and De Morgan's laws follow directly by checking the complement equations against \texttt{compl\_unique}.
\end{proof}

\begin{proposition}[Derived Partial Order]
Define $a \le b$ (\texttt{BoolAlg.ble a b}) by $a \sqcap b = a$. Then:
\begin{enumerate}
\item $a \le b \iff a \sqcup b = b$ (\texttt{le\_iff\_sup}) and $a \le b \iff a \sqcap b^c = \bot$ (\texttt{le\_iff\_inf\_compl\_eq\_bot}).
\item $\le$ is a bounded partial order with least element $\bot$, greatest element $\top$, greatest lower bound $a \sqcap b$, and least upper bound $a \sqcup b$.
\item Complementation reverses order: $b^c \le a^c \iff a \le b$ (\texttt{compl\_le\_compl\_iff}).
\end{enumerate}
\end{proposition}

\section{Equivalence of Boolean Algebras and Boolean Rings}

\begin{definition}[Boolean Ring]
A \emph{Boolean ring} (\texttt{BoolRing R}) is a structure $(R, 0, 1, +, \cdot)$ satisfying associative, commutative addition with identity~$0$ and self-inverse $a + a = 0$ (\texttt{add\_self}), associative, commutative, idempotent multiplication ($a \cdot a = a$, \texttt{mul\_idem}) with identity~$1$, and left distributivity $a(b + c) = ab + ac$.
\end{definition}

As a preliminary algebraic remark, we also formalize an \emph{idempotent ring} (\texttt{IdemRing R}) assuming only an associative ring with additive inverses and $x \cdot x = x$, without assuming commutativity or characteristic~$2$, and prove directly that $a + a = 0$ (\texttt{idemRing\_char\_two}) and $ab = ba$ (\texttt{idemRing\_comm}) by expanding $(a+a)^2 = a+a$ and $(a+b)^2 = a+b$.

\begin{theorem}[Boolean Algebra $\leftrightarrow$ Boolean Ring Equivalence \cite{stone1936}]
Let $B$ be a type.
\begin{enumerate}
\item Given $A : \mathrm{BoolAlg}\,B$, defining symmetric difference
\[
a \triangle b := (a \sqcap b^c) \sqcup (a^c \sqcap b) \qquad (\texttt{symDiff})
\]
yields a Boolean ring $A.\mathrm{toBoolRing} = (B, \bot, \top, \triangle, \sqcap)$.
\item Conversely, given $S : \mathrm{BoolRing}\,B$, defining
\[
a \sqcup b := a + b + ab, \qquad a \sqcap b := ab, \qquad a^c := 1 + a, \qquad \bot := 0, \qquad \top := 1
\]
yields a Boolean algebra $S.\mathrm{toBoolAlg}$.
\item These constructions form an exact round-trip bijection between \texttt{BoolAlg B} and \texttt{BoolRing B}:
\[
(A.\mathrm{toBoolRing}).\mathrm{toBoolAlg} = A \quad (\texttt{boolAlg\_of\_boolRing\_of\_boolAlg}),
\]
\[
(S.\mathrm{toBoolAlg}).\mathrm{toBoolRing} = S \quad (\texttt{boolRing\_of\_boolAlg\_of\_boolRing}).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), the key identities are $(a \triangle b)^c = (a \sqcap b) \sqcup (a^c \sqcap b^c)$ (\texttt{compl\_symDiff}), which expands both $(a \triangle b) \triangle c$ and $a \triangle (b \triangle c)$ to the same four odd-parity minterms (\texttt{symDiff\_assoc}), and $a \sqcap (b \triangle c) = (a \sqcap b) \triangle (a \sqcap c)$ (\texttt{inf\_symDiff\_distrib}). For (2), every Boolean algebra axiom reduces via characteristic~$2$ cancellation ($x + x = 0$) and idempotence ($x^2 = x$). For (3), the algebra round-trip uses $\top \triangle a = a^c$ (\texttt{symDiff\_top}) and $(a \triangle b) \triangle (a \sqcap b) = a \sqcup b$ (\texttt{symDiff\_inf\_eq\_sup}); the ring round-trip expands $u = a(1+b) = a + ab$ and $v = (1+a)b = b + ab$, observes $uv = 0$, and concludes $u + v + uv = a + b$. Structure equality uses \texttt{BoolAlg.ext} and \texttt{BoolRing.ext} via function extensionality.
\end{proof}

\section{Filters, Prime Filters, Ultrafilters, and Atoms}

\begin{definition}[Filters, Ultrafilters, and Atoms]
Let $B$ be a Boolean algebra. A \emph{filter} $F$ (\texttt{Filter B}) is a predicate on $B$ such that $\top \in F$, $a, b \in F \implies a \sqcap b \in F$, and $a \in F \land a \le b \implies b \in F$.
\begin{itemize}
\item $F$ is \emph{proper} (\texttt{ProperFilter F}) if $\bot \notin F$.
\item $F$ is \emph{prime} (\texttt{PrimeFilter F}) if $F$ is proper and $\forall a, b,\, a \sqcup b \in F \implies a \in F \lor b \in F$.
\item $F$ is \emph{maximal proper} (\texttt{MaxProperFilter F}) if $F$ is proper and every proper filter $G \supseteq F$ satisfies $G \subseteq F$.
\item $F$ satisfies the \emph{ultrafilter property} (\texttt{IsUltra F}) if $F$ is proper and $\forall a,\, a \in F \lor a^c \in F$.
\item For $a \in B$, the \emph{principal filter} generated by $a$ (\texttt{principalFilter a}) is $\{x \in B : a \le x\}$.
\item An element $a \in B$ is an \emph{atom} (\texttt{IsAtom a}) if $a \neq \bot$ and $\forall x,\, x \le a \implies x = \bot \lor x = a$.
\end{itemize}
\end{definition}

For any filter $F$ and element $a \in B$, the adjoined filter $\langle F, a \rangle = \{x : \exists f \in F,\, f \sqcap a \le x\}$ (\texttt{adjoinFilter F a}) extends $F$, contains $a$, and is proper if and only if $a^c \notin F$ (\texttt{proper\_\allowbreak adjoinFilter\_iff}).

\begin{theorem}[Ultrafilter Characterization Theorem]
For every filter $F$ on a Boolean algebra $B$, the following are equivalent (\texttt{ultrafilter\_tfae}):
\begin{enumerate}
\item $F$ is a maximal proper filter (\texttt{MaxProperFilter F});
\item $F$ is a prime filter (\texttt{PrimeFilter F});
\item $F$ is proper and $\forall a \in B,\, a \in F \lor a^c \in F$ (\texttt{IsUltra F}).
\end{enumerate}
\end{theorem}
\begin{proof}
To show (1) $\implies$ (3) (\texttt{maxProper\_iff\_ultra}), given $a \in B$, if $a^c \notin F$ then \texttt{adjoinFilter F a} is a proper filter extending $F$ and containing $a$, forcing $a \in F$ by maximality. Conversely, if (3) holds and $G \supseteq F$ is proper with $x \in G$, then $x \notin F$ would yield $x^c \in F \subseteq G$ and hence $\bot = x \sqcap x^c \in G$, a contradiction. For (2) $\iff$ (3) (\texttt{prime\_iff\_ultra}, proved constructively with zero axioms), primality applied to $a \sqcup a^c = \top \in F$ yields $a \in F \lor a^c \in F$; conversely, if $a \sqcup b \in F$ and $a \notin F$, then $a^c \in F$, so $(a \sqcup b) \sqcap a^c = b \sqcap a^c \in F$, and upward closure gives $b \in F$.
\end{proof}

\begin{theorem}[Principal Ultrafilters Correspond to Atoms]
For every element $a \in B$:
\[
\mathrm{IsUltra}(\mathrm{principalFilter}\,a) \iff \mathrm{IsAtom}\,a \qquad (\texttt{principalFilter\_isUltra\_iff\_isAtom}),
\]
and equivalently $\mathrm{MaxProperFilter}(\mathrm{principalFilter}\,a) \iff \mathrm{IsAtom}\,a$ (\texttt{principalFilter\_\allowbreak maxProper\_iff\_isAtom}) and $\mathrm{PrimeFilter}(\mathrm{principalFilter}\,a) \iff \mathrm{IsAtom}\,a$ (\texttt{principalFilter\_\allowbreak prime\_iff\_isAtom}).
\end{theorem}
\begin{proof}
A principal filter $\uparrow a$ is proper iff $a \neq \bot$. If $\uparrow a$ is an ultrafilter and $x \le a$, then either $a \le x$ (giving $x = a$) or $a \le x^c$ (giving $x \le x \sqcap x^c = \bot$, hence $x = \bot$). Conversely, if $a$ is an atom, then for any $x \in B$ we have $a \sqcap x \le a$, so either $a \sqcap x = a$ (meaning $a \le x$) or $a \sqcap x = \bot$ (meaning $a \le x^c$).
\end{proof}

\section{The Finite Stone Representation Theorem and Cardinality Corollary}

We now specialize to an arbitrary finite Boolean algebra on $\mathrm{Fin}\,n$ (\texttt{[BoolAlg (Fin n)]}). Since equality on $\mathrm{Fin}\,n$ is decidable, both the order relation $a \le b$ (\texttt{decBle}) and the atom predicate $\mathrm{IsAtom}\,a$ (\texttt{decIsAtom}, via recursive decidable quantification \texttt{decForallFin}) are decidable. Let $\mathrm{Atoms}(n) := \{a : \mathrm{Fin}\,n \mid \mathrm{IsAtom}\,a\}$ (\texttt{Atoms n}), let $\mathrm{atomList}(n)$ be the duplicate-free list of all atoms obtained by filtering the canonical enumeration $\mathrm{allFins}(n)$, and let $|\mathrm{Atoms}(n)| := \mathrm{atomCount}(n) := \mathrm{length}(\mathrm{atomList}(n))$.

\begin{lemma}[Existence of Atoms and Finite Ultrafilter Principality]
Let $B = (\mathrm{Fin}\,n, \bot, \top, \sqcup, \sqcap, (-)^c)$ be a finite Boolean algebra.
\begin{enumerate}
\item Every nonzero element $x \neq \bot$ dominates at least one atom: $\exists a,\, \mathrm{IsAtom}\,a \land a \le x$ (\texttt{exists\_atom\_le}).
\item Every ultrafilter $F$ on $B$ is principal and generated by an atom: $\exists a,\, \mathrm{IsAtom}\,a \land F = \mathrm{principalFilter}\,a$ (\texttt{finite\_ultrafilter\_\allowbreak principal}).
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), define $\mathrm{belowCount}(x)$ to be the number of elements $y \in \mathrm{Fin}\,n$ with $y \le x$. Whenever $y \le x$ and $y \neq x$, transitivity gives $\{z : z \le y\} \subseteq \{z : z \le x\}$ while $x$ belongs to the latter but not the former, so $\mathrm{belowCount}(y) < \mathrm{belowCount}(x)$ (\texttt{belowCount\_\allowbreak lt\_of\_lt}). Strong induction on $\mathrm{belowCount}(x)$ therefore produces an atom $a \le x$: if $x$ is not already an atom, some $y$ with $\bot < y < x$ has strictly smaller $\mathrm{belowCount}$ and dominates an atom $a \le y \le x$.

For (2), let $a$ be the finite meet (\texttt{finInf}) of all elements of $F$ in $\mathrm{allFins}(n)$. Meet-closure gives $a \in F$, while $a \le y$ holds for every $y \in F$, so $F = \mathrm{principalFilter}\,a$; by \texttt{principalFilter\_\allowbreak isUltra\_iff\_isAtom}, $a$ is an atom.
\end{proof}

\begin{theorem}[Atomic Join Decomposition]
For every element $x$ in a finite Boolean algebra on $\mathrm{Fin}\,n$, letting $\mathrm{atomsBelow}(x)$ denote the list of all atoms $a \le x$ and $\mathrm{finSup}$ the finite join,
\[
x = \bigsqcup \{a \in \mathrm{Atoms}(n) : a \le x\} \qquad (\texttt{eq\_sup\_atoms\_below}).
\]
\end{theorem}
\begin{proof}
Set $s = \mathrm{finSup}(\mathrm{atomsBelow}(x))$. Clearly $s \le x$ because every summand satisfies $a \le x$. To prove $x \le s$, it suffices to show $x \sqcap s^c = \bot$. If $x \sqcap s^c \neq \bot$, then \texttt{exists\_atom\_le} supplies an atom $a \le x \sqcap s^c$, yielding both $a \le x$ (so $a \in \mathrm{atomsBelow}(x)$, hence $a \le s$) and $a \le s^c$, contradicting \texttt{atom\_not\_le\_compl}.
\end{proof}

Equipping the function space $X \to \mathsf{Bool}$ with pointwise Boolean operations gives the power-set Boolean algebra \texttt{powerSetBoolAlg X}. A \emph{Boolean algebra isomorphism} (\texttt{BoolAlgIso}) is a bijection preserving $\bot, \top, \sqcup, \sqcap$, and $(-)^c$.

\begin{theorem}[Finite Stone Representation Theorem \cite{stone1936,birkhoff1967}]
For any finite Boolean algebra on $\mathrm{Fin}\,n$, the Stone map
\[
\Phi : \mathrm{Fin}\,n \longrightarrow (\mathrm{Atoms}(n) \to \mathsf{Bool}), \qquad \Phi(x)(a) := \mathrm{decide}(a \le x) \quad (\texttt{stoneMap})
\]
is a Boolean algebra isomorphism (\texttt{finite\_stone\_representation}) with inverse
\[
\Phi^{-1}(S) := \bigsqcup \{a \in \mathrm{Atoms}(n) : S(a) = \mathsf{true}\} \quad (\texttt{stoneInv}).
\]
\end{theorem}
\begin{proof}
That $\Phi$ preserves $\bot, \top, \sqcap, \sqcup$, and $(-)^c$ follows pointwise from the atom laws $a \not\le \bot$, $a \le \top$, $a \le x \sqcap y \iff (a \le x \land a \le y)$, $a \le x \sqcup y \iff (a \le x \lor a \le y)$ (\texttt{atom\_le\_sup\_iff}), and $a \le x^c \iff a \not\le x$. For the round-trip identities, $\Phi^{-1}(\Phi(x)) = \mathrm{finSup}(\mathrm{atomsBelow}(x)) = x$ by \texttt{eq\_sup\_atoms\_below} (\texttt{stoneInv\_\allowbreak stoneMap}), while $\Phi(\Phi^{-1}(S))(a) = S(a)$ follows from \texttt{atom\_le\_finSup\_iff} and the fact that two atoms satisfy $a \le b \iff a = b$ (\texttt{stoneMap\_\allowbreak stoneInv}).
\end{proof}

\begin{corollary}[Cardinality of Finite Boolean Algebras]
For every finite Boolean algebra on $\mathrm{Fin}\,n$,
\[
n = 2^{\mathrm{atomCount}(n)} \qquad (\texttt{finite\_boolAlg\_card\_pow\_two}).
\]
In particular, the cardinality of every finite Boolean algebra is a power of~$2$ (\texttt{exists\_pow\_two\_card}).
\end{corollary}
\begin{proof}
Composing three explicit bijections:
\[
\mathrm{Fin}\,n \xrightarrow{\;\Phi\;} (\mathrm{Atoms}(n) \to \mathsf{Bool}) \xrightarrow{\;\sim\;} (\mathrm{Fin}\,k \to \mathsf{Bool}) \xrightarrow{\;\mathrm{encodeBits}_k\;} \mathrm{Fin}(2^k),
\]
where $k = \mathrm{atomCount}(n)$ (using the duplicate-free list indexing bijection \texttt{atomsBijFin} and binary encoding/decoding \texttt{bitsBij}), yields a bijection $\mathrm{Fin}\,n \simeq \mathrm{Fin}(2^k)$. Applying the pigeonhole principle on $\mathrm{Fin}$ (\texttt{pigeonhole}, \texttt{card\_le\_of\_inj}, \texttt{fin\_card\_eq\_of\_bij}) forces $n = 2^k$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{BooleanAlgebras.lean} (1{,}601 lines, 66{,}611 bytes, 124 theorems and 42 definitions/structures/classes/instances) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and zero custom axioms. Table~\ref{tab:axioms} records the complete 26-declaration \texttt{\#print axioms} audit archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Join idempotence & \texttt{BoolAlg.sup\_idem} & \emph{none} \\
Meet idempotence & \texttt{BoolAlg.inf\_idem} & \emph{none} \\
Absorption law & \texttt{BoolAlg.sup\_inf\_self} & \emph{none} \\
Complement uniqueness & \texttt{BoolAlg.compl\_unique} & \emph{none} \\
Involution & \texttt{BoolAlg.compl\_compl} & \emph{none} \\
First De Morgan law & \texttt{BoolAlg.compl\_sup} & \emph{none} \\
Second De Morgan law & \texttt{BoolAlg.compl\_inf} & \emph{none} \\
Order reversal & \texttt{BoolAlg.compl\_le\_compl\_iff} & \texttt{propext} \\
Idempotent ring char.\ 2 & \texttt{idemRing\_char\_two} & \emph{none} \\
Idempotent ring comm. & \texttt{idemRing\_comm} & \emph{none} \\
Algebra to ring & \texttt{BoolAlg.toBoolRing} & \emph{none} \\
Ring to algebra & \texttt{BoolRing.toBoolAlg} & \emph{none} \\
Round-trip (algebra) & \texttt{boolAlg\_of\_boolRing\_of\_boolAlg} & \texttt{Quot.sound} \\
Round-trip (ring) & \texttt{boolRing\_of\_boolAlg\_of\_boolRing} & \texttt{Quot.sound} \\
Maximal $\iff$ ultra & \texttt{maxProper\_iff\_ultra} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime $\iff$ ultra & \texttt{prime\_iff\_ultra} & \emph{none} \\
Ultrafilter TFAE & \texttt{ultrafilter\_tfae} & \texttt{propext, Classical.choice, Quot.sound} \\
Principal ultra $\iff$ atom & \texttt{principalFilter\_isUltra\_iff\_isAtom} & \texttt{propext} \\
Principal max $\iff$ atom & \texttt{principalFilter\_maxProper\_iff\_isAtom} & \texttt{propext, Classical.choice, Quot.sound} \\
Principal prime $\iff$ atom & \texttt{principalFilter\_prime\_iff\_isAtom} & \texttt{propext} \\
Atom below nonzero & \texttt{exists\_atom\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Atomic join decomp. & \texttt{eq\_sup\_atoms\_below} & \texttt{propext, Classical.choice, Quot.sound} \\
Finite ultra principal & \texttt{finite\_ultrafilter\_principal} & \texttt{propext, Classical.choice, Quot.sound} \\
Finite Stone rep. & \texttt{finite\_stone\_representation} & \texttt{propext, Classical.choice, Quot.sound} \\
Cardinality $n = 2^{|\mathrm{Atoms}|}$ & \texttt{finite\_boolAlg\_card\_pow\_two} & \texttt{propext, Classical.choice, Quot.sound} \\
Power-of-2 cardinality & \texttt{exists\_pow\_two\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of \texttt{BooleanAlgebras.lean} (namespace \texttt{BooleanAlgebras}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}